\documentclass[11pt]{article}
\usepackage[margin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Pmt}{\mathcal P}
\newcommand{\ind}{\mathbf 1}
\title{Almost-full finite forcing and universal minimizing sets for permutons}
\author{requirebuzz}
\date{December 17, 2026}
\begin{document}
\maketitle
\begin{abstract}
Given any $\varepsilon>0$, one fixed family of order statistics of degree
$O(\varepsilon^{-1/2}\log(1/\varepsilon))$ has fibers homeomorphic to
every closed subset of the product of the Hilbert cube and the permuton
space. Each point of the fiber carries the indicated permuton inside a
single square of mass greater than $1-\varepsilon$. The construction
gives rational forcing when the closed set is effectively specified.
We also show that no fixed degree suffices for almost-full embeddings
of a generic target.
\end{abstract}
\section{Statements}
A permuton is a probability on the unit square with uniform marginals.
We write $\Pmt$ for the compact space of permutons with the weak
topology. The density $t_\pi$ is the probability that an iid sample,
listed in increasing horizontal order, has vertical order $\pi$.
A degree-$k$ statistic is a linear combination of the length-$k$
densities. Finiteness of forcing means uniqueness from the degree-$k$
density vector for some $k$. An induced subpermuton is obtained by
normalizing the restriction and applying its marginal rank maps.

\begin{theorem}\label{thm}
For each $0<\varepsilon<1$ there are a degree $k$, rational degree-$k$
statistics $P\ge0,U,V$, a fixed interval $J$, and $\alpha>1-\varepsilon$.
For every closed $K\subset[0,1]^{\mathbb N}\times\Pmt$ there is a real
$\tau$ such that
\[
 Z_\tau=\{\mu\in\Pmt:P(\mu)+(U(\mu)-\tau)^2=0\}
\]
is homeomorphic to $K$. Under this homeomorphism the point
$(w,\nu)$ has $V(\mu)=w_0$, $\mu(J^2)=\alpha$, and induced
subpermuton on $J^2$ equal to $\nu$. For effectively closed $K$ one
can compute a rational $\tau$ from an index for its complement.
The squared objective can also be taken to have degree $k$, where
$k=O(\varepsilon^{-1/2}\log(1/\varepsilon))$ as $\varepsilon\downarrow0$.
\end{theorem}

In particular a singleton gives a finitely forcible extension of any
permuton by a square of mass greater than $1-\varepsilon$. The objective
can be rational for a computable target. Every nonempty compact
metrizable space is a minimizing set in this single fixed-degree family,
using its embedding into the Hilbert cube. Every closed subset of
$[0,1]$ is a $V$-image of some such fiber. Empty fibers are allowed, but
are not minimizing sets.

\begin{theorem}\label{rev}
For each fixed $k$, an open dense subset of $\Pmt$ consists of
permutons lying on nonconstant local curves with a constant degree-$k$
density vector. For a residual set of targets $\nu$, any sequence of
finitely forcible extensions embedding $\nu$ with mass tending to one
has forcing degree tending to infinity.
\end{theorem}

This is related to the finite forcing of special permutons by
Glebov, Grzesik, Klimo\v{s}ov\'a and Kr\'al'
(\href{https://arxiv.org/abs/1307.2444}{arXiv:1307.2444}, Theorems 2--5,7),
and to the almost-full embedding theorem for graphons of
Kr\'al', Lov\'asz, Noel and Sosnovec
(\href{https://arxiv.org/abs/1809.05973}{arXiv:1809.05973}, Theorems 1,2,13).
The graphon embedding operates on a different object and does not
imply the statement above. The theorem concerns representability, not
an intrinsic characterization of finitely forcible permutons; compare
Borga, F\'eray and Winkler
(\href{https://arxiv.org/abs/2611.12104}{arXiv:2611.12104}, Section 8.3).

\section{The finite constraint language}
Use finitely many independent permuton draws or their individual
coordinates as pins. Integrate products of same-axis order indicators
and rational coordinate polynomials. Each coordinate power is a
product of comparisons to further independent uniform coordinates
on that axis. Nested integrals and products use fresh draws inside
each copy, retaining any shared outer pins. Conditioning on the two
total coordinate orders yields a rational combination of pattern
densities; unused draws give padding to a common degree. The same
holds for a comparison of two coordinates on the same draw's axis
with coordinates on other draws. We never compare different axes
by a primitive order test.

Use a square integrated against the specified nonnegative selector
to require an equality. All selectors below are products of squares,
ordinary order indicators, and nominal nonnegative constants;
cumulative differences used as \emph{integrand factors inside a
readout} are not claimed to be nonnegative outside the constrained
set. Clear all unknown denominators in the error before squaring.
Having imposed earlier constraints, each divided denominator is
nonzero almost everywhere on pins where it is used. Each square rule
has nonnegative cost also when earlier constraints fail. Thus one
sum of finitely many such costs enforces the rules in the given order.

\section{Rational cuts and completion}
Choose a small rational $c\asymp\varepsilon$, with
$c<\varepsilon/32$, and place four work intervals $I_a$ of lengths
$4c,4c,2c,h$ with three intervening gaps of length $c/3$.
Here $h=1-13c$. Their last endpoint is $B=1-2c$; a gap of
length $c$ separates them from $C=[1-c,1]$. Write
$I=\bigcup_a I_a$, $L=1-3c$, $J=I_4$, and $\lambda=1-c/(2L)$.

Choose a rational polynomial $p$ of mean zero on each of $I,C$ with
\[
 \sigma=c^{-1}\int_C p^2,\qquad
 \|p\|_{I,\infty}\|p\|_{C,\infty}/\sigma<c/8.
\]
Indeed let $q=T_d(2x/B-1)^2$ with Chebyshev degree
$d=\lceil A c^{-1/2}\log(1/c)\rceil$. Then $0\le q\le1$ on $[0,B]$,
whereas $M=q(1)\ge c^{-8}$ for large fixed $A$. On $C$ its logarithmic
derivative is $O_A(c^{-1}\log(1/c))$ by the hyperbolic cosine formula;
on a terminal interval of length
$\delta\asymp_A c/\log(1/c)$ it is at least $M/2$.
Set $p=(x-a)q+b$ and solve the two rational linear mean equations.
The denominator is the difference of the two means of $q$, positive;
the formula for $a$ is a difference of $xq$ means divided by that
denominator, so $a,b=O(1)$. Thus $\|p\|_I=O(1)$ and
$\|p\|_C=O(M)$. On at least half of the terminal interval
$|x-a|\ge\delta/4$; since $M\delta\to\infty$, this gives
$\sigma\gtrsim M^2\delta^3/c$.

Let $m(x)=\int_{u\le x}p(v)\,d\mu(u,v)$, with target
$m_0(x)=\int_0^x\ind_{\rm gaps}(u)p(u)\,du$. Its nine piece polynomials
$l_i$ may be assumed distinct, by small rational perturbations
preserving the two means. Distinct constant pieces require nonzero
integrals over the corresponding intervening gap unions. Distinct
antiderivative pieces require nonzero integrals over intervening
nonempty proper subunions of $I$, none containing $I_1$. Neither type
of indicator is in the span of $\ind_I,\ind_C$. Any nonzero
nine-piece step function with these boundaries has at most eight
sign changes and can be separated by a polynomial of degree at most
eight, by placing a root at each change. Thus each excluded equality
is a proper linear hyperplane even within the degree bound. Constant
and antiderivative pieces cannot agree because $p$ is nonzero.

Enforce $\prod_i(m-l_i)=0$ on a uniform pin, and
$\int x^j(m-m_0)\,dx=0$ for $0\le j\le36(\deg p+1)$.
The prescribed moments of $m_0$ are rational constants.
Continuity ensures that away from intersections of the $l_i$ the
branch is constant. The continuous difference $m-m_0$ cannot change
sign more often than the number of intersections (a change across a
zero interval is counted once at its boundary). A polynomial of the
allowed degree with one root per change would have strictly positive
integral against a nonzero difference after a choice of overall sign.
This proves $m=m_0$. The analogous \emph{separate} transpose rule gives
$m^\top(y)=\int_{v\le y}p(u)\,d\mu(u,v)=m_0(y)$.
The gate $G_a(x)=\prod_{b\ne a}(m(x)-l_b(x))^2$ selects the
corresponding interval off a finite set. Use the analogous vertical
gate on that axis. On each gap the equation $x-y=0$ with its horizontal
gate forces the whole gap marginal to be carried by the identity;
the vertical marginal then precludes any other points above that gap.

For an \emph{inner} integral that should restrict to a work or control
interval, use the difference of the cumulative gates of its
neighboring gaps after dividing by their known rational integrals;
use the constants $0,1$ at the endpoints. These factors are exact
indicators off the gaps. The remaining gap contributions are known
rational polynomial integrals against the identity. In particular,
for cumulative integrals with pins inside their required intervals,
a gap's contribution is either complete or absent, on each axis.
This implements unweighted and polynomially weighted rectangle
cumulatives without fixed-coordinate comparisons. Outer pins are
selected using the nonnegative gates, not the cumulative differences.

For any measure $\rho$ on $I^2$ with both marginals $\ind_I\,dx$,
put $\lambda\rho$ in $I^2$ and the identity on the gaps. Define
$A(x)=E_\rho[p(Y)\mid X=x]$, $A'(y)=E_\rho[p(X)\mid Y=y]$, and
$D=\int p(x)p(y)\,d\rho$. Complete on $I\times C,C\times I,C^2$
respectively with densities
\[
 \frac{1-\lambda-\lambda A(x)p(y)/\sigma}{c},\qquad
 \frac{1-\lambda-\lambda A'(y)p(x)/\sigma}{c},\qquad
 \frac{1/2+\lambda Dp(x)p(y)/(c\sigma^2)}{c}.
\]
They are positive: the first two corrections are less than $c/8$
vs.\ $1-\lambda\ge c/2$ and the third is at most $Lc/64$ in absolute
value. Unweighted row mass equals one, using
$(1-\lambda)L/c=1/2$ and the zero means. The weighted row moment
is zero off the gaps: on $I$ the two terms $\lambda A$ cancel,
and on $C$ the terms $\pm\lambda Dp(x)/(c\sigma)$ cancel.
Columns are identical after transposition. This verifies the prescribed
$m,m^\top$. To force the completion without evaluating conditional
expectations pointwise, impose the three formulas integrated up to
every rectangle pin, including the work-square marginal constraints.
For example the integral of $A$ over an initial segment of $I_a$
is exactly the weighted $\rho$ mass over that segment and all of $I$.
Continuity of rectangle cumulative functions gives equality for all
pins and hence a unique completion.
\section{Routing, clocks, and a real-valued array}
Use local affine coordinates in the four work intervals and prescribe
the masses of $\rho$ by the array
\[
 \begin{pmatrix}c&c&c&c\\2c&c&c&0\\c&c&0&0\\0&c&0&h-c\end{pmatrix}.
\]
Row and column sums agree with interval lengths.
All positive cells in the first three rows and first three columns
have uniform local marginals after division by mass.
Cells $11,22$ each contain the mixture of uniform parameters $s\in[0,1]$
on the five lines
\[
 (s,s),\ (s,s/2),\ (s,(1+s)/2),\
 (s/2,s),\ ((1+s)/2,s)
\]
with weights $1/3,1/6,1/6,1/6,1/6$. Both marginals are uniform.
Force their line union by the product of line equations, and each
line's weighted cumulative in its full-range $s$ coordinate by the
known polynomial integral of the product of squared equations of
the other four lines. The weight removes all competing lines and is
positive away from their intersections, which have zero mass from
the marginals. This proves uniqueness and supplies independent
same-value, half-value, and upper-half axis transfers as actual pins.

Cell $12$ contains a normalized uniform-marginal measure $D_0$;
force $21$ to be its transpose by the two independent identity pins
in $11,22$. With a half-value pin on either axis and an identity pin
on the other, these cells permit joint reads at $(s,t)$ and
$(s/2,t)$, or at $(s,t)$ and $(s,t/2)$: for example with
$(s,s/2)$ in $11$, $(t,t)$ in $22$, read the half horizontally in
$12$ via its transpose in $21$, using $t$ on the horizontal axis
in $I_2$ and $s/2$ on the vertical axis in $I_1$.
Cell $33$ is absent; normalized residual cells $13,23,31,32$
carry clocks as follows.

Put $b_n=2^{-n}$, $B_n=(b_n/2,b_n)$, $\phi(x)=(x-1/2)(1-x)$.
On $B_n$ want $g(s)=b_n\phi(s/b_n)$, $d(s)=b_ng(s)$,
$r(s)=r_ng(s)$, $u(s)=\tau g(s)$ and $v(s)=w_0g(s)$.
These extend continuously by zero at boundaries and are
1-Lipschitz for input ratios in $[0,1]$.
For $13$ and $23$ use the normalized CDF
\[
 st+\eta\sum_a f_a(s)Q_a(t),\qquad f=(g,d,r,u,v).
\]
Here $Q_a(t)=\int_0^t q_a(z)\,dz$ for rational pairwise orthogonal
zero-mean polynomials $q_a$ of degrees 1 through 5. For small fixed
rational $\eta>0$ the density is at least $1/2$.
The $a$th function is read from the $q_a$-weighted horizontal
cumulative divided by $\eta\int q_a^2$ and the CDF equation itself
is enforced at two independent uniform pins. Use the transpose
in cells $31,32$, matching the functions with the identity pins.
Use the halving line to prescribe $g(s/2)=g(s)/2$,
$d(s/2)=d(s)/4$ and the upper-half line to prescribe $g=d=\phi$
on $[1/2,1]$. This uniquely specifies $g,d$. The clock reading
$b(s)=d(s)/g(s)$ therefore equals $b_n$ on $B_n$.
The last three ratios are tied to registers below.

For $a$ fixed real registers per cell choose
\[
 P_j(x)=\frac{d^a}{dx^a}[(x-1/2)^{a+j}(x-1)^a],
 \quad 0\le j<a,\qquad Q=\phi'.
\]
Each $P_j$ has zero moments against all polynomials of degree
less than $a$ on $[1/2,1]$, by integration by parts. Given registers
$z_{nm,j}$ of absolute value at most two, define a density for $D_0$
on $B_n\times B_m$ by
\[
 1+\zeta Q(t/b_m)\sum_j z_{nm,j}P_j(s/b_n).
\]
Choose fixed rational $\zeta>0$ small enough for positivity.
The zero moments give uniform marginals and cancel all finished
bands in the following moment cumulatives:
\[
 \begin{aligned}
 M_i&=\zeta^{-1}\left(\int_{x\le s,y\le t}x^i\,dD_0-\frac{s^{i+1}t}{i+1}\right)\\
 &=b_n^{i+1}b_m\phi(t/b_m)\sum_j R_{ij}(s/b_n)z_{nm,j},
 \qquad R_{ij}(x)=\int_{1/2}^x y^iP_j(y)\,dy .
 \end{aligned}
\]
Changing row monomials to $(y-1/2)^i$ shows that the lowest coefficient
of $\det R$ is the product of the nonzero leading local coefficients
of the $P_j$ and the determinant of the positive definite Hilbert
matrix $(1/(i+j+1))$. Thus $\det R$ vanishes at finitely many $x$,
and the array is rationally readable almost everywhere.

To force constancy within a band, pick two independent pins
$(s,s/2),(s',s')$ from $11$, restricting to $s/2<s'<s$ by the two
same-axis tests. At any independent vertical pin impose
$(b(s)-2b(s'))(z(s,t)-z(s',t))=0$.
Pairs from the same band are precisely the nontrivial constraints:
otherwise $s'$ is in the next band. Almost every ordered pair in
one band is tested. Use $22$ on the vertical axis similarly.
Fubini yields a constant vector on each open band rectangle.
The $M_0$ equation determines the CDF there and hence the density
by mixed differentiation. Nonnegativity of that density, with
$Q$ attaining both signs, bounds
$\|\sum z_jP_j\|_\infty$ uniformly in the band. Finite-dimensional
norm equivalence gives a uniform bound on every register even for
an otherwise unconstrained solution. Boundary lines have zero mass.
Pointwise polynomial rules and nearest-neighbor rules now use
the identical and halving pins. The first row and column can be
selected with the upper-half pins, whose appropriate coordinate
ranges exactly over $B_0$.

\section{An effective closed condition with unique history}
Here is the compiler used in the array. Input is a sequence
of a fixed finite number of real tracks in $[0,1]$ at each tape
position. Consider a fixed effectively closed condition on this
sequence, presented by an enumeration of rational open finite
cylinders. The forbidden cylinders may be enumerated as rational
Euclidean open balls on finitely many coordinates (an open box is
a union of such balls). Normalize their tests to $G(x)>0$, where
$G=(R^2-\sum_{i\in F}(x_i-c_i)^2)/H$ has total absolute
coefficient sum at most one. The required condition is that all
these tests have $G\le0$.

A deterministic one-sided tape machine enumerates the balls and
computes $G$ one term at a time; it never branches according to
an input real. For each test it puts $1+G$ into a fresh register
in a new tape position, thereafter squaring that register at every
step. A positive test makes the register unbounded. Otherwise
it stays in $[0,1]$. An analogous independent register at each
position is initialized with $2x-1$ for each input coordinate and
squared at every step, ruling out input outside $[0,1]$.
An unused amplification register is set to one. These rules continue
even when the enumeration has no further outputs.

For precision about the finite machine: the cylinder description,
coordinate indices, and integer numerators and denominators are
kept in finite alphabets on the tape. A moving head reads any
specified input location, with input tracks copied unaltered at each
step, and carries finitely many real work registers for the running
sum, its next product and temporary coefficients. A bounded rational
coefficient $a/b$ may be created from its signed binary numerator
and positive denominator by repeated halving and addition, with a common
binary scaling giving $1/2\le b2^{-\ell}<1$. The division is the
polynomial equation $y(b2^{-\ell})=a2^{-\ell}$ and has a single
solution. On an allowed input the real register magnitudes remain
at most two; the coefficient-sum normalization bounds all
partial sums and products. Digital control selects from finitely
many elementary operations (copy, addition, multiplication, rational
constant update and the stated nonzero division). A monotone
allocation pointer selects unused amplification slots, and every
test writes exactly once to its designated slot. Digital tape
movements and pointer searches are ordinary finite-state transitions.
With time as the row index, require each next cell symbol and work
register to be the prescribed local update from its current left,
central and right neighbors, copying the neighboring registers into
auxiliary slots on the current row and checking these copies by
horizontal constraints. Finite alphabets and the head and boundary
flags are imposed by one-hot polynomial equalities. Impose the left
and bottom indicators at index zero and zero after a neighbor
step from any preceding location; they are exactly the genuine
boundary indicators. Absent-head work registers are zero.
Each guarded update becomes a polynomial residual multiplied by
the zero-one guard determined by the local digital states.
The bottom row fixes the blank work tape and the single initial head.
By induction in time the history is unique, including all auxiliary
neighbor copies. Thus there is a finite list of point and nearest
neighbor polynomial rules whose bounded solutions are precisely the
unique histories of allowed inputs. No countable family of equations
is being appended to the objective: each member of this finite list
is tested over all its admissible pins simultaneously.

\section{Reading the target in one large square}
Fix a computable enumeration $(d_i)$ of the distinct dyadic
rationals in $(0,1)$. At index $n=2^i$ declare $n$ special and let
$e_n=d_i$; otherwise let $e_n=0$. Denote the desired target CDF by
$F_\nu$. Two bottom-row input tracks encode its table with
\[
 Y_{nm}=F_\nu(e_m,e_n)=
 \begin{cases}
 x^+_{n+m}&n\le m\text{ and both special},\\
 x^-_{n+m}&n>m\text{ and both special},\\
 0&\text{otherwise}.
 \end{cases}
\]
The sum of two powers of two identifies their unordered pair
uniquely: a single binary one arises only from a repeated index,
and two ones identify the two distinct indices. Unused entries
are fixed to zero. Record the computable special flags and $e_n$
in further bottom-row tracks. Encoding any computable real as an
input requirement is effective closed: enumerate rational cylinders
separating unequal values with computable error bounds.

Here are the finite routing rules for the array. Copy one bottom-row
stream vertically unchanged, and shift a second copy one place left
at each time, yielding position $m+n$ at $(n,m)$. The three-valued
comparison between $n$ and $m$ is propagated from the bottom and
left boundaries by copying the preceding row's left neighbor.
Its diagonal reads position $n=m$ from the \emph{unchanged} copy;
enforce that reading as a horizontally constant register along
that row. All shifts are expressible by the previously described
neighbor-copy rules. This supplies both indices' bottom input data,
the sum-address data and the comparison flag everywhere.

In the local coordinates of $J$ let
\[
 a_n=(c/h)2^{-n-1},\quad
 l_n=(1-c/h)e_n+\sum_{(e_j,j)<(e_n,n)}a_j,\quad r_n=l_n+a_n/2 .
\]
The disjoint intervals $(l_n,l_n+a_n)$, ordered by $(e_n,n)$,
have total length $c/h$. Their centers are uniformly computable
because the index comparisons are decidable and the tails are
geometric. To keep the machine itself fixed as $c$ varies, store
the center track in the form of the two fixed computable sequences
$e_n$ and $q_n=\sum_{(e_j,j)<(e_n,n)}2^{-j-1}+2^{-n-2}$,
and use $r_n=(1-c/h)e_n+(c/h)q_n$ in the clock constraint.
Thus the only change is in rational coefficients. The normalized Lebesgue rank of a point in the $n$th
gap with respect to the complement $S$ is $e_n$.
Use the computable center track to force the clock ratio
$r(s)/g(s)=r_n$ on $B_n$ on both axes; at each point the array
has both relevant indices' tracks, so identical pins suffice.
Tie both $u/g$ and $v/g$ to the globally copied $\tau$ and $w_0$
registers. The statistics $U,V$ read these constant ratios by
integrating $u,v$ against the gate of a horizontal clock interval
and dividing by the known corresponding integral of $g$.
This denominator is positive and rational: on the interval the
gate is a known polynomial, and every monomial integral against
$g$ is a sum of geometrically scaled rational integrals. These
statistic formulas are finite rational expressions with constant
denominators; normalization is not being evaluated at an
unfixed point.

On $14$ enforce the graph
\[
 (s,R(s)),\qquad R(s)=r_n+(c/h)(s-3b_n/4),\quad s\in B_n,
\]
and fix its horizontal marginal to $c\,ds$. On $42$ use the
transpose with vertical marginal $c\,dt$. These are polynomial
equalities after clearing the clock denominators.
Each band maps onto its gap with slope $c/h$; thus these two
cells use up $h\,dy$ on the gaps on their respective $J$ axes.
Cell $44$ is then supported on $S^2$ and has both marginals
$h\ind_S\,dy$. In particular its mass is $h-c$.

With independent pins $(s,R(s))$ in $14$ and $(R(t),t)$ in $42$,
equate the normalized $44$ cumulative at $(R(t),R(s))$ to
the $Y_{nm}$ register read in $12$ at $(s,t)$. On these gaps
the cumulative is exactly the induced permuton's CDF at
$(e_m,e_n)$. The full collection of dyadic pair values fixes the
CDF by continuity, while any given permuton has a unique
lift to cell $44$ using the quantiles of the normalized uniform
measure on $S$. Those quantiles and the rank maps are mutually
inverse almost surely for these two marginals. The final completed
permuton has
\[
 \mu(J^2)=\lambda(h-c)>1-15c>1-\varepsilon.
\]
The gap graph routing is therefore paid for only in the missing
mass, not by replacing the target with a finite approximation.

\section{Uniformity in the closed input}
The dyadic CDF coordinates realize $\Pmt$ as an effectively
closed subset of a product of unit intervals. Indeed the
boundary values and all nonnegative rectangle differences at
dyadic arguments imply coordinatewise monotonicity and the
one-coordinate Lipschitz bound from the uniform marginals.
They give a unique continuous CDF on the whole square, and
coordinate evaluations are continuous for the weak topology
because the marginals have no atoms. All the previously stated
track constants and equality or validity conditions are effective
closed in the same product representation.

We next give a \emph{single} effective closed relation containing
all desired section types. For an effectively closed section,
use $\tau=2^{-e-2}$ where the program of index $e$ enumerates
the complement. Admit these values plus zero, putting no extra
condition at zero. The code set is effectively closed and each
nonzero code has a computable isolating open interval. Enumerate
as forbidden each product of such an isolating interval with
an open cylinder in the program's enumeration. For arbitrary
closed sections, use the separate Cantor coding
$\tau=1/2+\sum_{i\ge0}\beta_i3^{-i-1}$, $\beta_i\in\{0,1\}$.
List all rational open cylinders; for the desired section put
$\beta_i=1$ on a collection covering its relative complement and
only there. The two finite prefixes for each selected bit are
separated by rational open sets in the code space. Thus the
condition that no cylinder with bit one contains the input is
effectively closed jointly in code and input. The code space
is itself effectively closed. The union of these two effectively
closed relations, intersected with the common consistency conditions,
is effectively closed and uses one fixed enumerator.

Feed this relation into the compiler. A legal $(w,\nu,\tau)$
fixes all bottom tracks, and therefore all array registers,
all five clocks, every work cell, and the exterior completion.
Conversely the forced measurements of any zero of the objective
produce such a bounded array and therefore a legal input.
The CDF table and all $w_j$ are readable continuously by evaluation
at rational pins strictly inside suitable bands and outside the
finite zero sets of $R$ (one can fix a pin pair per coordinate).
Such evaluation is continuous even for singular permutons: the
boundary lines have zero mass and the integrands are continuous
weights off those lines. It is also computable from a computable
permuton, by approximating the boundary indicator from either
side with error uniformly controlled by the marginal lengths.
Hence the bijection from $Z_\tau$ to $K$ is continuous;
compactness proves it is a homeomorphism.

All of the compiler, polynomial operations, number of registers,
and readout depths are fixed independently of $c$ and $K$. The
only growing ingredient is the cut polynomial of degree $O(d)$.
Each gate uses a fixed number of factors; rationals are eliminated
a fixed number of times along any formula. There are $O(d)$ cut
moments but their errors are added, not multiplied. The degree
of the coordinate powers and the number of sample draws
in a summand are consequently $O(d)$, also after squaring
$U-\tau$ and padding. This proves Theorem~\ref{thm}.

\section{Degree limitations and computability}
Reweight a permuton $\mu$ by a strictly positive weight
$1+\sum_i a_i f_i$ with continuous $f_i$, normalize, and restore
both marginals by their rank maps. The resulting permuton
$\mu_a$ has analytic pattern densities in $a$: both ranks
preserve order and the exact density integral is the product
of the sample weights divided by their mean to the pattern
length. The derivatives at zero are continuous in $\mu$
and are polynomials on any mixture line of permutons.
Fix $k$ and let $r$ be the maximum rank of the degree-$k$
derivative over all permutons and finite weight lists.
Choose one realizing minor. It is nonzero on an open dense
set because on each line to a realizing permuton it is a
nonidentically zero polynomial.

All pattern statistics together admit arbitrarily high ranks:
at the uniform square use the weights
$(x^j-1/(j+1))(y-1/2)$ for $1\le j\le r+1$. They preserve
marginals, and their corresponding moment derivatives form a
positive definite Gram matrix. These moments are pattern statistics
by the finite sampling rule. The analogous minor is again nonzero
on an open dense set. At a point in both sets, choose $r$
directions giving full degree-$k$ rank and one more direction
increasing rank for the unrestricted statistics. In this local
$(r+1)$-parameter family the degree-$k$ rank remains exactly
$r$: lower semicontinuity gives the lower bound, and a derivative
after reweighting remains a continuous reweighting direction
after dividing by the positive initial weight and applying the
inverse rank maps. The constant rank theorem supplies a
positive-dimensional local fiber; the higher-degree minor
renders its image locally injective in permuton space.
For the second assertion of Theorem~\ref{rev}, intersect these
open sets over degrees. A permuton with a subpermuton of mass
$\alpha$ differs from that normalized rank-restored restriction
by a weak error tending to zero as $\alpha\to1$, since deleted
mass is $1-\alpha$ and coordinate rank displacements are at most
$1-\alpha$. Thus it eventually belongs to the open set
prohibiting each given bounded forcing degree.

For clarity, the decision consequence is a fixed-degree
$\Pi^0_1$ completeness statement about \emph{zero} minimum of
the rational nonnegative objectives above. A program's nonhalting
is equivalent to nonemptiness of an effective closed section
that is a fixed singleton unless the program halts, then empty.
For the converse complexity bound, the minimum of the
without-replacement statistic over all length-$N$ permutations
is at most the permuton minimum (sample $N$ points from the
permuton). Conversely, turn a minimizing permutation into
a block permuton of $N$ equal squares along its permutation.
Except with probability at most $\binom{k}{2}/N$, a length-$k$
sample hits distinct blocks and has exactly the without-replacement
statistic distribution. This bounds the discrepancy in the
two minima by $\binom{k}{2}\sum_\pi |a_\pi|/N$ for objective
coefficients $a_\pi$. A positive minimum is thus semidecidable,
with quantitative approximation still possible.

Finally, there are rational instances whose minimizing set has
no computable point: use the effectively closed set of binary
sequences that disagree in coordinate $e$ with the output of
program $e$ on its own index whenever the output is a bit.
It is nonempty by choosing each available opposite bit, but no
computable sequence satisfies the condition. Fix any computable
target permuton and apply the effective fiber construction.
The computable readouts transfer a putative computable minimizer
to a computable binary sequence, a contradiction.

\par\medskip\noindent AI tools used: ChatGPT
\end{document}